\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=26mm,bottom=26mm,headheight=15pt,headsep=10mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,xcolor,booktabs,enumitem,fancyhdr,microtype}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{titlesec}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{ink}{HTML}{123551}
\definecolor{sea}{HTML}{08655E}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,pdftitle={A Deterministic PTAS for Exact Matching Optimization in General Graphs},pdfauthor={Yuya Ryuzaki}]{hyperref}
\usepackage[nameinlink,noabbrev,capitalize]{cleveref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{0.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .6ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .4ex}{.6ex}
\setlist{leftmargin=1.65em,itemsep=.23em,topsep=.4em}
\setlist[itemize]{label=$\bullet$}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\eps}{\varepsilon}
\newcommand{\dif}{\mathbin{\triangle}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\raw}{q^{\mathrm{raw}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\hexref}[1]{Hexagon preprint #1, 2026.\ \url{https://hexagonmath.org/#1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} A Deterministic PTAS for Exact Matching\\[3pt] Optimization in General Graphs\par}
\vspace{9pt}
{\large\href{https://hexagonmath.org/users/user_9e73adcc-aa88-43f5-82a3-da9423c1c2f6}{Yuya Ryuzaki}}\par
\vspace{3pt}
{\small 31 December 2026}
\end{center}
\begin{abstract}
We give a deterministic $(1-\eps)$-approximation for maximizing the number of red edges in a perfect matching subject to a hard upper bound. The running time is $N^{O(\eps^{-11})}$ for input length $N$.
If an alternating cycle adds at most $H$ red edges with positive net gain at least $\delta$ times the number added, we find a profitable cycle changing $O(H/\delta^3)$ red edges in polynomial time. We make a long exchange optimal under several costs and compare two laminar families of odd cuts to exclude a vertex from all cheap exchanges through an anchor. When local search stalls, we use fractional perfect matchings to find cuts crossed by few target edges. Guessing those edges gives a bounded-depth recursion. We formalize the approximation guarantee and bit complexity in Lean.
\end{abstract}

\section{Introduction}
A cycle whose edges alternate between red and blue has just two perfect matchings. With a budget one below the number of red edges, the optimum is zero, although a convex combination of the two matchings uses the entire budget. Thus even an arbitrarily small violation of the upper bound can change the objective substantially.

Let $G=(V,E)$ be a finite loopless undirected multigraph on $n$ vertices with red indicator $w:E\to\{0,1\}$. Write $w(X)=\sum_{e\in X} w_e$. For an integer $k\ge0$, the budget problem EM-OPT asks for
\[
 \OPT(G,k)=\max\{w(X):X\text{ is a perfect matching of }G,\ w(X)\le k\}.
\]
Throughout the paper, a matching is perfect unless explicitly described as partial. Two parallel edges can form an alternating cycle of length two.

\begin{theorem}\label{thm:main}
Given $G,w,k$ and rational $0<\eps<1$, a deterministic algorithm reports infeasibility or returns a perfect matching $X$ such that
\[
 (1-\eps)\OPT(G,k)\le w(X)\le k .
\]
The algorithm uses $N^{O(\eps^{-11})}$ bit operations for input length $N$, with $n$ in unary.
\end{theorem}

\paragraph{Scope.}
The upper bound on red edges is exact. We prove the budget guarantee only. Interchanging the colors gives a guarantee on the number of blue edges, which need not yield a relative guarantee for a lower quota on red edges. The bound gives no polynomial-time guarantee for exact matching when one takes $\eps$ inversely proportional to $k$.

\subsection{Related work and the obstruction in general graphs}
Exact Matching asks whether a given red count is attainable \cite{py}. Mulmuley, Vazirani and Vazirani gave a randomized parallel algorithm \cite{mvv}. Recent preprints report deterministic subexponential time on general graphs \cite{goel} and quasipolynomial time on bipartite graphs \cite{cong}. Our argument does not use either bound.
Yuster \cite{yuster} studied a different relaxation, allowing a matching to miss two vertices while attaining the target red count.

D\"urr, El Maalouly and Wulf introduced the budget optimization problem and proved a deterministic factor-three guarantee on bipartite graphs \cite[Theorem 1]{demw}. A previous preprint \cite[Theorem 1 and Corollary 2]{bip} gives bipartite PTASs for both budgets and quotas. We retain its strategy of improving a matching and splitting a block when improvements stall. 

In a bipartite graph one can direct alternating paths consistently. In a general graph an alternating closed walk may reuse a matching edge in opposite directions. For instance, take two triangles joined by a bridge between vertices $a$ and $d$. Color the unique perfect matching blue and the four remaining edges red. Starting at $a$, go around its triangle, cross the bridge, go around the other triangle and return across the bridge. This alternating walk gains four red edges with multiplicity, yet there is no profitable flip \cite[Section 7.2]{bip}.

\subsection{The local theorem and the two uses of cuts}
Fix a reference matching $M$. An \emph{exchange} is a matching $X$ for which $M\dif X$ is one alternating cycle. Visiting a vertex or using an edge in an exchange refers to this cycle. For any matching $X$, let
\[
 a(X)=w(X\setminus M),\quad l(X)=w(M\setminus X),\quad
 c(X)=a(X)+l(X),\quad g(X)=a(X)-l(X).
\]
The size $c$ counts red changes and leaves the number of blue changes unrestricted.

\begin{theorem}[Local search]\label{thm:local}
Given $M$, an integer $H\ge1$ and rational $0<\delta\le1$, suppose some exchange $T$ satisfies
\begin{equation}\label{eq:promise}
 a(T)\le H,\qquad g(T)\ge\delta a(T)>0 .
\end{equation}
In deterministic polynomial time one can find an exchange $X$ with
\begin{equation}\label{eq:local}
 0<g(X)\le c(X)\le FH,\qquad F=(16K/\delta)^3,\quad K=2^{30}.
\end{equation}
Without the promise the procedure either returns such an $X$ or correctly reports that \eqref{eq:promise} has no witness.
\end{theorem}

Call an exchange \emph{cheap} if $c(T)\le2H$, regardless of its gain. Every witness in \eqref{eq:promise} is cheap. Guess a vertex $s$ on that witness by trying every vertex. The local algorithm deletes edges while preserving \emph{all} cheap exchanges visiting $s$. It may return any exchange satisfying \eqref{eq:local}.

Two uses of cuts must be distinguished. Inside local search, a long exchange $D$ and $M$ minimize several costs simultaneously. For one cost, a long chain of odd cuts has large total dual weight. For each cut on the chain, a second cost forces any cheap exchange through $s$ and one particular sample vertex to cross that cut excessively. Summing in the first tree rules out a sample vertex. This step never guesses the crossing edges of a chain.

Outside local search, we need to retain just one unknown target. A stall yields a cost for which $M$ is optimal and a segment of the target has large negative cost. The dual supplies a balanced cut for every fractional comparison point. We convert this existence statement into a list of cuts and then enumerate small sets of crossing edges. Sections~\ref{sec:stall}--\ref{sec:finish} can be read using \cref{thm:local} and the coordinate construction in \cref{sec:coord}.

\section{One long exchange optimal under several costs}
Write $M_v$ for the matching edge incident with $v$. On $e=uv\notin M$ set
\[
 \bar w_e=\tfrac12(w(M_u)+w(M_v)),\qquad
 c_e=w_e+\bar w_e,\qquad g_e=w_e-\bar w_e .
\]
Set $c_e=g_e=0$ on $M$. Each removed matching edge contributes both halves, so the sums give the functions defined above. In particular $|g_e|\le c_e\le2$, and the half-integral edge values sum to integers on matchings.

Maximize $g-(\delta/3)c$ by weighted matching. If the optimum is zero then \eqref{eq:promise} is impossible since it implies $g(T)\ge(\delta/2)c(T)>0$. Otherwise take a maximizing matching $Y$. The objective is additive over the disjoint alternating cycles of $M\dif Y$, so some cycle has positive objective. Flip just that cycle in $M$ to obtain $D$. Thus $M\dif D$ is a single cycle. Put $C=c(D)$. Return $D$ if $C\le FH$.

\subsection{A potential for changing the long exchange}
For $C>FH$ let $R=100n^2$ and put
\begin{equation}\label{eq:bonus}
 b(t)=\frac{\lfloor RK(t^2H)^{1/3}\rfloor}{R},\qquad
 b=b(C),\qquad \tau=\frac{g(D)+b}{C}.
\end{equation}
Here $b/C<\delta/16$ and $\delta/3<\tau\le1+\delta/16$. We maintain the strict lower bound on $\tau$. Use a reward $u$ supported on $D\setminus M$ with
\[
 u(D)=b,\qquad \frac78\frac bC c_e\le u_e\le\frac98\frac bC c_e
       \quad(e\in D\setminus M).
\]
For any matching $Y$ with $x=c(Y)/C\in[0,1]$, counting both selected and unselected edges of $D$ gives
\begin{equation}\label{eq:concave}
 u(Y)/b\le\min\{9x/8,\,1-7(1-x)/8\}\le x^{2/3}.
\end{equation}
Indeed the last difference is at least $\min(x,1-x)/8$ by concavity on each half and evaluation at $0,1/2,1$. For $0<x<1$ this margin is at least $1/(8n)$ since $C\le n$ is integral. The unrounded value at $C$ is at least one. Thus the margin absorbs the downward rounding by at most $1/R$ at $c(Y)$. We obtain $u(Y)\le b(c(Y))$. This holds at zero directly and for $x\ge1$ by monotonicity.

Define $d=\tau c-g-u$. Then $d(M)=d(D)=0$ and $|d_e|\le3c_e\le6$. If a matching has negative cost, one cycle in its symmetric difference with $M$ has negative cost. Flipping only that cycle gives an exchange $D'$ with $d(D')<0$. In particular $c(D')>0$ and
\begin{equation}\label{eq:raise}
 g(D')>(\tau-9b/(8C))c(D')>0,\qquad
 \frac{g(D')+b(c(D'))}{c(D')}>\tau .
\end{equation}
Return $D'$ if $c(D')\le FH$. Otherwise replace $D$ by $D'$ and restart the reward tests. For a fixed residual graph, \eqref{eq:raise} strictly increases $\tau$ at every replacement. The integer pair $(g(D),c(D))$ determines $\tau$ uniquely, including the rounding in \eqref{eq:bonus}. Hence no pair recurs, even if different cycles have the same pair. There are only $O(n^2)$ pairs. We restart this count after an edge deletion.

\subsection{The rewards to test}
Fix a cyclic orientation of $M\dif D$. For every consecutive interval $I$ of its $D$-edges with $0<q=c(I)\le C/2$, take $p_e=1$ on $I$ and $p_e=-q/(C-q)$ on the remaining cycle edges of $D$. Test both
\[
 u_e^\pm=(1\pm p_e/8)(b/C)c_e \quad(e\in D\setminus M).
\]
Their total rewards are $b$. There are $O(n^2)$ tests. If no replacement occurs, $M,D$ minimize every tested cost $d$. The two cost sums on $I$ differ by $bq/(4C)$ in absolute value. In particular there is a tested cost satisfying
\begin{equation}\label{eq:interval}
 |d(I)|\ge bq/(8C).
\end{equation}
Reversing the cyclic order does not change the family of intervals.

\section{Coordinates on a dual tree}\label{sec:coord}
\subsection{Duality and the tree metric}
Consider a rational cost $d$ vanishing on $M$ for which $M$ is optimal. We use the weighted blossom algorithm \cite{edmonds} in the cut formulation of \cite[Sections 1.2--1.4]{vondrak} to obtain optimal vertex variables $y_v$ and a laminar support of positive odd-cut variables $z_A$. Write $\partial A$ for the cut, $t_X(A)=|X\cap\partial A|$, and $s_e$ for slack. The duality gap formula is
\begin{equation}\label{eq:dual}
 \begin{aligned}
 s_{uv}&=d_{uv}-y_u-y_v-\sum_{A:uv\in\partial A}z_A\ge0,\\
 d(X)&=\sum_{e\in X}s_e+\sum_A z_A(t_X(A)-1).
 \end{aligned}
\end{equation}
The second identity uses the optimal value zero. If nonnegative weights are needed, add a common constant to edge costs and subtract half that constant from the resulting vertex variables. Parallel edges can use the dual for a cheapest representative. Every optimal matching uses only tight edges and crosses each positive cut once.

Give the edge of the inclusion tree corresponding to $A$ length $z_A$. Place a vertex at its smallest containing node, or at the root if there is none. Contract zero lengths while retaining vertex identities. A graph edge is drawn along the unique tree path between its ends. One may reroot, replacing shores by complements, merge repetitions of the same unoriented cut, and subdivide a tree edge by splitting its length. We call a positive-length tree edge a \emph{branch}. At a point $P$ set
\[
 q_P(v)=y_v+\dist(P,v).
\]
On the path of $uv$ we have $q_P(u)+q_P(v)=d_{uv}-s_{uv}$.

\subsection{A signed coordinate for an arbitrary exchange}\label{sec:signed}
Orient $M\dif X$ for a single exchange $X$. Along a graph edge from $u$ to $v$ with lowest common ancestor $L$, define a raw value at the moving point $P$ by
\[
\begin{array}{c|cc}
 &u\ \text{to}\ L & L\ \text{to}\ v\\ \hline
 X\text{-edge}&q_P(u)&-q_P(v)\\
 M\text{-edge}&-q_P(u)&q_P(v)
\end{array}
\]
At $L$ keep both limiting values, including when a portion has zero length. The jump is $-d_e+s_e$ on an $X$-edge and zero on an $M$-edge. Values agree at consecutive graph edge endpoints. During motion the raw slope per unit traveled is $+1$ on $X$ and $-1$ on $M$.

For each branch let $A$ denote the shore away from the root. Its unique $M$-edge is $m_A$. Set $\sigma_X=1$ if the cycle enters $A$ on $m_A$, $-1$ if it leaves on $m_A$, and zero if it does not use $m_A$. This rule applies even when $t_X(A)>1$. Integrate $\sigma_X$ against length from the root to $P$ to obtain $\Phi_X(P)$. At each passage put
\[
 h_X=\Phi_X(P)+\raw(P).
\]
The corrected value is constant along any traversed $M$-edge $j$, so we write it as $h_X(j)$. On an $X$-edge its motion away from the jump is nondecreasing because $\Phi_X$ is 1-Lipschitz.

\begin{lemma}[Variation]\label{lem:var}
The total rise during motion on branch $A$, excluding jumps, is $z_A(t_X(A)-1)$. If $|d_e|\le3c_e$ and $T$ is a cheap exchange then
\begin{equation}\label{eq:cheap}
 \Var(h_T)\le\sum_{e\in T}|d_e|+d(T)\le12H,\qquad
 \sum_{A:t_T(A)>1}z_A\le 3H .
\end{equation}
\end{lemma}
\begin{proof}
Let $r$ be one if $m_A$ is used by the cycle and zero otherwise. There are $r$ passages on $M$ and $t_X(A)-1+r$ on $X$. Their raw signed change sums to the stated amount. The correction cancels because a closed walk traverses each branch equally often in both directions. All corrected motion is nondecreasing. Adding the slacks at jumps to the total rise gives $d(X)$ by \eqref{eq:dual}. For $T$ we have $\sum|d_e|\le6H$, and a cut with more than one crossing has at least three by oddness.
\end{proof}

Call branches with $t_T(A)>1$ \emph{bad for $T$}. For the optimal exchange $D$ from Section~2 there is no rise during motion and no slack at jumps. Thus $h_D$ is a translate of the cumulative sum of $-d$ along the cycle. Differences at fixed positions in the edge order, specifying before or after a jump, survive rerooting.

\subsection{Two passages through one branch}
On a branch crossed by $M\dif D$, let $v_m,v_f$ be the ends in $A$ of its $M$-edge $m_A$ and its $D$-edge $f_A$. At a point $P$ on this branch put
\begin{equation}\label{eq:Delta}
 \beta(P)=q_P(v_m),\quad \gamma(P)=q_P(v_f),\quad
 \Delta_A=\beta(P)-\gamma(P)=d(D[A]).
\end{equation}
Here $D[A]$ denotes the internal edges of $D$. For the last equality, entry on $M$ and exit on $D$ have raw values $\beta,\gamma$. Entry on $D$ and exit on $M$ have raw values $-\gamma,-\beta$. In either case the label change is the sum of $-d$ on the internal edges. Both functions have slope $-1$ in the direction of increasing depth. At a branch endpoint we use the limiting values from that branch.

Root the tree at the guessed anchor $s$. For a cheap exchange $T$ through $s$, let $h_T^0=h_T(M_s)$ and $Q_T(P)=|h_T^0-\Phi_T(P)|$. Then $|h_T^0|=|y_s|$ and $Q_T$ is 1-Lipschitz. At every passage of the exchange,
\begin{equation}\label{eq:raw}
 |h_T^0-\Phi_T(P)-\raw(P)|\le15H
\end{equation}
by Lemma~\ref{lem:var}, even with $12H$ in place of $15H$. At a jump this holds on both sides. On a path from $s$ to a visited vertex every good branch is traversed by the cycle on its unique $M$-edge. Since the raw value there is $\sigma_T\beta$, at interior points of those branches
\begin{equation}\label{eq:deriv}
 \big|Q_T(P)-|\beta(P)|\big|\le15H,\qquad
 \frac{dQ_T}{dt}=-\sgn\beta(P)\quad\text{if }|\beta(P)|>15H ,
\end{equation}
where $t$ denotes depth. The derivative follows by taking the sign in \eqref{eq:raw}.

\section{Deleting edges without seeing a cheap exchange}\label{sec:delete}
Let $J$ be the minimal subtree containing the vertices of $M\dif D$. Every branch of $J$ is traversed by one $M$-edge and one distinct $D$-edge. The single-node case is allowed. All tests use the root $s$. When a deletion occurs, restart Section~2 in the remaining graph.

At each node $P$ of depth at most $8H$ put $Q(P)=|y_s|$. At a deeper node take the median of $|\beta|$ with respect to length on the last $8H$ of the path to $P$. Even off $J$, the unique $M$ crossing defines $\beta$. If a cheap exchange $T$ through $s$ visits a vertex at or below $P$, then
\begin{equation}\label{eq:median}
 |Q(P)-Q_T(P)|\le23H .
\end{equation}
At small depths this follows by the Lipschitz bound. At larger depths the bad part has length at most $3H$ out of $8H$. On the rest use \eqref{eq:deriv} and the distance at most $8H$ to $P$. This controls a strict majority.

\paragraph{Test 1.} For every edge of $M\dif D$ and every node $P$ on its tree path require
\begin{equation}\label{eq:point}
 \big||\raw(P)|-Q(P)\big|\le50H .
\end{equation}
Check both values at a jump and include endpoints, even on a path of length zero. An anchored cheap exchange using the edge would have an endpoint below or at $P$. Reversing traversal preserves the set of absolute values, so \eqref{eq:raw} and \eqref{eq:median} imply the test. On failure delete the edge if it is outside $M$. For an $M$-edge delete all non-$M$ edges incident with either end, since every exchange visiting an end must use the $M$-edge.

\paragraph{Test 2.} For every ancestor--descendant pair $U,V$ in $J$ require
\begin{equation}\label{eq:lip}
 |Q(V)-Q(U)|\le\dist(U,V)+46H .
\end{equation}
On failure choose a cycle vertex of $M\dif D$ at or below $V$ and delete all its non-$M$ edges. Such a vertex exists by minimality of $J$. A cheap exchange through $s$ visiting it would imply the test by \eqref{eq:median} applied twice to the same exchange.

\paragraph{Test 3.} For each such pair whose nonempty path consists of branches with $|\Delta_A|>200H$ and common sign $\eta=\sgn\Delta_A$, require
\begin{equation}\label{eq:drift}
 |Q(V)-Q(U)+\eta\dist(U,V)|\le52H .
\end{equation}
Use the same deletion as in Test 2. To see its validity, apply Test 1 at the two ends of each branch to the limiting values $\beta,\gamma$. Their magnitudes differ by at most $100H$. Hence they have opposite signs and each magnitude exceeds $50H$. Since both decrease at the same rate and $\beta-\gamma$ is constant, $\sgn\beta=\eta$ and $|\beta|>50H$ throughout the branch. If one cheap anchored exchange reaches below $V$, integrate \eqref{eq:deriv} over this entire path. On bad portions the error in slope is at most two, giving error $6H$ in total. Adding $46H$ from the endpoints gives \eqref{eq:drift}.

All tests are polynomial. The median can be read from the distribution of finitely many absolute values of affine functions of slope $-1$, by splitting at zeros and sorting endpoint values.

\section{What survives the tests}\label{sec:no-delete}
\begin{lemma}[Internal cost]\label{lem:internal}
If the three tests pass, every branch of $J$ satisfies $|\Delta_A|\le2000H$.
\end{lemma}
\begin{proof}
Orient each branch with $|\Delta_A|>200H$ from parent to child if $\Delta_A<0$, and from child to parent otherwise. Call these orientations arrows. By \eqref{eq:drift}, $Q$ increases along a directed path up to a bounded error.

Consider a node $P$ with $Q(P)>300H$. At every passage, including both sides of a jump, Test~1 gives
\[
  |\raw(P)|=|h_D-\Phi_D(P)|\ge Q(P)-50H>250H .
\]
Since $D$ is optimal, its slack vanishes and a jump has magnitude $|d_e|\le6$. A change of sign would require a jump larger than $500H$. The values also agree at graph endpoints. Thus any sequence of local transitions at $P$ preserves sign, even if it includes edges drawn entirely at $P$.

For each incident branch, pair the departure from $P$ along it with the subsequent return. Write $r_{\rm out},r_{\rm in}$ for their raw values at $P$. With $\beta,\gamma$ evaluated at that end of the branch, the two possible orders give
\[
\begin{array}{c|cc|c}
 & \multicolumn{2}{c|}{(r_{\rm out},r_{\rm in})} & \\
 \text{end at }P & M\text{ enters }A & D\text{ enters }A & r_{\rm out}-r_{\rm in}\\ \hline
 \text{parent}&(\beta,\gamma)&(-\gamma,-\beta)&\Delta_A\\
 \text{child}&(\gamma,\beta)&(-\beta,-\gamma)&-\Delta_A
\end{array}
\]
The child end reverses the order because the excursion there goes into the complement of $A$. Opposite signs force $|\Delta_A|>200H$ by the lower bound above. Conversely, $|\Delta_A|>200H$ forces opposite signs since Test~1 gives $\big||r_{\rm out}|-|r_{\rm in}|\big|\le100H$. The table therefore gives
\[
  \text{outgoing arrow}\ \Longleftrightarrow\ r_{\rm out}<0<r_{\rm in},
  \qquad
  \text{incoming arrow}\ \Longleftrightarrow\ r_{\rm in}<0<r_{\rm out}.
\]
Pairs without an arrow have the same sign and contribute zero to the number of positive departures minus positive returns.

Pairing each arrival instead with the \emph{next departure} along the cycle gives zero total difference by local sign preservation. The branch pairing computes the same difference as the number of incoming arrows minus the number of outgoing arrows. These numbers therefore agree. In particular, an entering arrow always has a continuation at such a node.

Suppose a branch has $|\Delta_A|>2000H$. Both ends have $Q>950H$ by Test 1. Follow its arrow and continue. The directed path from its initial node $P_0$ to any current node $P$ splits at the lowest common ancestor into at most two monotone paths. Applying Test 3 once per part gives
\[
 Q(P)\ge Q(P_0)+\dist(P_0,P)-104H>300H .
\]
The error is independent of the number of branches. There is always a next arrow, impossible in a finite tree.
\end{proof}

\begin{lemma}[Comparison of passages]\label{lem:near}
For any two passages of $M\dif D$ at points $P,R$ of the tree, with labels $h,h'$, including interior points of branches,
\begin{equation}\label{eq:near}
 |h-h'|\le2\dist(P,R)+10^5 H .
\end{equation}
\end{lemma}
\begin{proof}
At a node with $Q>1800H$ all raw passage values have the same sign. Local transitions preserve sign as above. So does each excursion into a branch and back, since opposite signs would give a difference at least $2(Q-50H)>2000H$, violating Lemma~\ref{lem:internal}. One cycle accounts for every passage, which proves the assertion.

First suppose $P,R$ are nodes. Test 2 via the lowest common ancestor gives
$|Q(P)-Q(R)|\le\dist(P,R)+92H$. For raw values of the same sign, Test 1 and the Lipschitz bound for $\Phi_D$ now suffice. For opposite signs connect the two passages along the path by using on each branch its crossing $M$-edge, whose label is constant. A change of sign, including a zero, occurs either at a node or along one branch. At a node the preceding paragraph gives $Q\le1800H$, so applying the two-node bound to both sides gives
$Q(P)+Q(R)\le\dist(P,R)+3784H$. In the branch case the sum of $Q$ at its endpoints is at most the branch length plus $100H$, since the raw values there differ just by the change of $\Phi_D$. Applying the two-node bound on the remaining pieces gives the same estimate. Thus $2\dist(P,R)+5000H$ suffices for nodes.

At an interior point switch to the $M$ passage at a cost of at most $2000H$ by \eqref{eq:Delta} and Lemma~\ref{lem:internal}. Move to the next node toward the other point at no label cost. If both points lie on one branch, the same comparison suffices directly. This proves \eqref{eq:near}. Under a new root a jump on a graph edge can move. One may use the original labels throughout, or incur at most six extra units at each end by changing the side of a jump.
\end{proof}

\section{A chain in one tree and a second cost for each cut}
For each tested cost take one dual tree and perform all three tests. Assume no deletion occurred. Set
\begin{equation}\label{eq:scales}
 B=b/2^{12},\qquad Z=b/2^{13},\qquad S=b^2/(2^{24} C).
\end{equation}
Since $C>FH$ and $b\ge(K/2)C^{2/3}H^{1/3}$, we have $S>10^8 H$ and $S+4<B$.

\subsection{A long chain with mass on both sides}
Choose a consecutive interval of $D$-edges with $C/2-2\le c(I)\le C/2$, possible since $c_e\le2$. By \eqref{eq:interval} take a cost with $|d(I)|\ge b/20$. The two $M$-edges immediately before and after $I$ have labels differing by at least $b/20$. Call its dual tree the first tree.

Place mass $c_e$ at the initial vertex of each cycle $D$-edge $e$. Root the tree at a centroid node for this mass, so every component after removing the root has mass at most $C/2$. Moving toward a component containing more than half the mass finds one. Continue to use the label comparisons established with root $s$.

Retain a branch when both $c(D[A])$ and $c(D[\bar A])$ are at least $B$. The upper side always has internal mass at least $C/2-2$, because only one $D$-edge can cross the cut. The lower internal mass is monotone under inclusion. Thus the retained branches form a rooted subtree, possibly trivial, and they are in $J$ since both sides contain cycle vertices.

Suppose the maximum retained depth is at most $Z$. The path of every cycle $M$-edge either meets the ball of radius $Z$ about the root or lies wholly in a subtree beyond a first discarded branch. In the latter case the cycle visits that subtree exactly once. Its unique crossing $M$-edge meets the ball at the attachment node. Walking inside the visit to that edge changes the label by at most $3B$, since each internal $D$-edge has $|d_e|\le3c_e$. Hence Lemma~\ref{lem:near} bounds every difference between cycle $M$-labels by
\[
 6B+4Z+10^5H<b/20 ,
\]
a contradiction. We obtain a chain $\cP$ from the centroid of total length greater than $Z$, all of whose cuts have internal mass at least $B$ on both sides.

\subsection{A common set of samples}
Give the cycle circumference $C$ by assigning length $c_e$ on its $D$-edges and zero on its $M$-edges. Mark positions $0,S,2S,\ldots$ below $C$. For each mark take the initial vertex of its positive-length $D$-edge, using half-open intervals. The resulting set $\cV$ satisfies
\begin{equation}\label{eq:samples}
 |\cV|\le C/S+1,\qquad 3H|\cV|< Z .
\end{equation}
Indeed the second inequality follows from $b^3\ge(K/2)^3C^2H$ and \eqref{eq:scales}. The need to cover $O(C^2/b^2)$ samples with a total length of order $b$ motivates the power $2/3$ in \eqref{eq:bonus}.

\subsection{Changing the cost}
Fix a cut of $\cP$. Call the side with smaller internal mass $A$, breaking ties deterministically. Let $m_0$ and $f_0$ be the crossing $M$- and $D$-edges. Orient the cycle to enter $A$ on $m_0$ and leave on $f_0$. The internal cycle $D$-edges on each side are consecutive. Since $B\le c(D[A])\le C/2$, a second tested cost $d'$ satisfies
\begin{equation}\label{eq:far}
 |d'(D[A])|\ge bB/(8C)=512S .
\end{equation}
Use its dual tree. In this tree let $h_0$ denote the $m_0$ label and $h_f$ the label just before the jump on $f_0$. Thus $|h_f-h_0|\ge512S$.

Call $A$ the left side and $\bar A$ the right. On each side take the sample on an internal $D$-edge nearest $f_0$ along that side, denoting it $v_L$ or $v_R$. Each lies within $S+4$ in cycle length of the corresponding endpoint of $f_0$. Indeed each side contains an internal interval of length at least $B>S+4$, the gap between marks is at most $S$, and moving a mark to an endpoint costs at most two. Samples remain fixed if the orientation is reversed.

\section{Crossing cuts force a choice of sample}\label{sec:cross}
\begin{lemma}[Sample selection]\label{lem:sample}
Given the two trees and the cut $A$ above, we can choose $v\in\{v_L,v_R\}$ without knowing $T$ so that every cheap exchange $T$ visiting $s$ and $v$ has $t_T(A)\ge3$.
\end{lemma}

\subsection{A path in the second tree}
The tree paths of $m_0$ and $f_0$ are disjoint. At an intersection \eqref{eq:near}, with at most six extra units for the jump on $f_0$, would contradict \eqref{eq:far}. Let $P_0,P_1$ be the ends of the shortest path between them, starting on $m_0$.

For each successive branch of this path let $U$ be the shore containing $f_0$. These shores shrink along the path. Both ends of $m_0$ are outside $U$ and both ends of $f_0$ inside. On the cycle $M\dif D$, the vertices in $U$ form one interval with boundary edges $m_U,f_U$ from $M,D$ respectively. One boundary edge lies on the left and one on the right. Write $\sigma(U)=+1$ if $m_U$ enters $U$, and $-1$ if it leaves. Starting just after $m_0$, the cycle first meets $U$ on the left, crosses $f_0$ inside $U$, and leaves $U$ on the right. Thus $m_U$ lies on the left for $\sigma(U)=+1$ and on the right for $\sigma(U)=-1$.

Stop just before the first branch whose $U$ misses either sample. If there is no such branch, stop at $P_1$. Denote the retained length by $a$. At distance $t$ from $P_0$ in the interior of a retained branch put
\[
 k(t)=h_D(m_U)-h_0 .
\]
Use the second cost for all labels here. Use zero as the initial value. As terminal value use $h_D(m_U)-h_0$ of the first excluded branch, or $h_f-h_0$ at $P_1$ if none was excluded. At internal nodes either adjacent value works. We claim
\begin{equation}\label{eq:tail}
 |k(t)-k(t')|\le2|t-t'|+E_0,\qquad |k(a)|\ge500S,\qquad E_0=2\cdot10^5H .
\end{equation}
The first bound follows from \eqref{eq:near}. For early termination, one boundary edge of the first excluded shore lies between $f_0$ and the lost sample along the short segment. Its label differs from $h_f$ by at most $3(S+8)+12$, allowing both choices at a jump. If it is the $D$-edge, take its passage inside the branch with the original anchor root. Its difference from the other passage is at most $2000H$ by Lemma~\ref{lem:internal}. Combining with \eqref{eq:far} proves the second bound. In particular exclusion on the very first branch would give incompatible initial and terminal estimates at $P_0$, so $a>0$.

\subsection{Forcing the orientation at a single cut}\label{sec:single}
For a retained shore $U$, let $P$ denote the side of the first cut containing $m_U$. Put
\[
 W_U=U\setminus P,\qquad Z_U=P\setminus U .
\]
Equivalently $P=A$ for $\sigma(U)=+1$ and $P=\bar A$ for $\sigma(U)=-1$. The four regions are $P\cap U$, $W_U=\bar P\cap U$, $\bar P\setminus U$ and $Z_U$. The edge $m_0$ joins $\bar P\setminus U$ to $Z_U$, and $m_U$ joins $Z_U$ to $P\cap U$. These are the only $M$-edges crossing either cut. In particular no $M$-edge crosses $W_U$. The two samples are inside $U$ on opposite sides of the first cut. Assign to this branch the sample on the opposite side of $W_U$ from $s$. An exchange visiting the assigned sample and $s$ must meet both $W_U$ and its complement.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  match/.style={draw=ink,line width=1.05pt},
  other/.style={draw=sea,line width=1.05pt,densely dashed},
  midarr/.style={postaction={decorate},decoration={markings,
    mark=at position .63 with {\arrow{Stealth[length=6.5pt,width=6pt]}}}}]
\fill[ink!4] (0,0) rectangle (10.8,4);
\fill[sea!12] (5.4,2) rectangle (10.8,4);
\fill[ink!12] (0,0) rectangle (5.4,2);
\draw[ink!55,densely dotted] (0,2) -- (10.8,2) (5.4,0) -- (5.4,4);
\node[ink] at (2.7,4.35) {$A$};
\node[ink] at (8.1,4.35) {$\bar A$};
\node[ink,anchor=east] at (-.15,3) {$U$};
\node[ink,anchor=east] at (-.15,1) {$\bar U$};
\node[ink] at (1.2,3.54) {$A\cap U$};
\node[sea] at (9.1,3.54) {$W_U=\bar A\cap U$};
\node[ink] at (1.7,.45) {$Z_U=A\setminus U$};
\node[ink] at (9.4,.45) {$\bar A\setminus U$};
\draw[match,midarr] (6.9,.85) -- (3.9,.85) node[midway,below=4pt] {$m_0$};
\draw[match,midarr] (2.7,1.25) -- (2.7,2.75) node[midway,left=5pt,fill=ink!4,inner sep=1.6pt] {$m_U$};
\draw[other,midarr] (3.9,3.12) -- (6.9,3.12) node[midway,above=5pt,fill=white,inner sep=1.6pt] {crosses $A$};
\draw[other,midarr] (8.1,2.75) -- (8.1,1.25) node[midway,right=5pt,fill=white,inner sep=1.6pt] {crosses $U$};
\foreach \x/\y in {6.9/.85,3.9/.85,2.7/1.25,2.7/2.75} \fill[ink] (\x,\y) circle (1.6pt);
\foreach \x/\y in {3.9/3.12,6.9/3.12,8.1/2.75,8.1/1.25} \fill[sea] (\x,\y) circle (1.6pt);
\end{tikzpicture}
\caption{The case $\sigma(U)=+1$, oriented to enter $A$ on $m_0$. The solid $M$-edges are the only crossings of $Z_U$. A cycle meeting both sides of $W_U$ under \eqref{eq:one} must use both dashed transitions. Endpoints in a region may be distinct.}
\label{fig:cross}
\end{figure}

Suppose an exchange $T$ visits both sides of $W_U$ and
\begin{equation}\label{eq:one}
 t_T(A)=t_T(U)=1 .
\end{equation}
The cycle $M\dif T$ crosses $W_U$ at least twice. Each such edge belongs to $T\setminus M$ and crosses at least one of $A,U$. Equation~\eqref{eq:one} permits only two crossings counted with multiplicity. Hence exactly one edge joins $W_U$ to $P\cap U$ and one joins $W_U$ to $\bar P\setminus U$. A diagonal edge to $Z_U$ would spend both crossings by itself.

Both crossings of $T$ are now accounted for, so neither $m_0$ nor $m_U$ belongs to $T$. These two edges belong to $M\dif T$ and are its only crossings of $Z_U$. The same holds on $M\dif D$, where $f_0$ and $f_U$ give the two transitions at $W_U$. Orient the two cycles alike at $m_0$. Each enters $Z_U$ once and leaves once, so their orientations also agree at $m_U$. See \cref{fig:cross}.

\subsection{Propagation to every earlier good branch}\label{sec:propagate}
Fix the same exchange $T$ and the same orientation, assuming \eqref{eq:one} and the two visits just used. Let $U'$ be any earlier shore, so $U\subseteq U'$.
\begin{itemize}
\item If $\sigma(U')=\sigma(U)$, then $W_U\subseteq W_{U'}$, so the exchange visits $W_{U'}$.
\item If $\sigma(U')\ne\sigma(U)$, the left--right rule of \cref{sec:single} gives $P'=\bar P$, where $P'$ contains $m_{U'}$. Thus $m_U$ lies entirely in $\overline{P'}$. In particular $m_U\ne m_{U'}$, the unique $M$-edge crossing $U'$. One endpoint of $m_U$ lies in $U\subseteq U'$, so the other must also lie in $U'$. Hence \emph{both endpoints lie in $U'\cap\overline{P'}=W_{U'}$}. The exchange uses $m_U$ and therefore visits $W_{U'}$.

\end{itemize}
In both cases $m_0$ is outside $U'$, giving the other visit. If $t_T(U')=1$, the preceding argument applied to $U'$ shows agreement at $m_{U'}$. This conclusion uses one witness throughout, even if earlier branches were assigned the other sample.

\subsection{Selecting the sample}
Fix a retained $U$ and a cheap exchange $T$ meeting both sides of $W_U$ and satisfying \eqref{eq:one}. Orient it as in \cref{sec:single} and reroot the second tree at $P_0$. The labels of $T,D$ on $m_0$ agree because it passes through the new root in the same direction. At an interior point of the branch for $U$, the raw values on $m_U$ agree by the orientation just proved. Compare the two integrals $\Phi_T$ and $\Phi_D$ from $P_0$ to that point. The integrands agree on the current branch and all earlier good branches. Their difference on the bad part has integral at most $2\cdot3H$ in absolute value. By \eqref{eq:cheap} the change of the $T$ label is at most $12H$. Combining these bounds gives
\begin{equation}\label{eq:gap}
 |k(t)|\le18H .
\end{equation}
Only differences of $D$ labels on $M$-edges enter this calculation. They are independent of the root, and \eqref{eq:cheap} applies to $T$ at the new root.

By \eqref{eq:tail}, $a\ge(500S-E_0)/2>12H$. Throughout the last $12H$ of length, $|k(t)|\ge500S-24H-E_0>18H$. Sum the lengths in this portion by assigned sample, counting only the part of each branch in the portion. Choose a sample assigned at least $6H$. A cheap exchange $T$ through this sample and $s$ meets both sides of $W_U$ for every branch assigned to it. If $t_T(A)=1$, every such branch in the last $12H$ would be bad, since $t_T(U)=1$ would imply \eqref{eq:gap}. Their total length exceeds $3H$, contradicting \eqref{eq:cheap}. This proves Lemma~\ref{lem:sample}.\hfill$\square$

\section{Local search algorithm and complexity}\label{sec:local-end}
Charge each branch of the first chain to the vertex selected by Lemma~\ref{lem:sample}, using its length $z_A$ \emph{in the first tree}. Different first cuts may use different second trees. Only the implication $t_T(A)\ge3$ is transferred. No lengths from distinct second trees are added.

The first chain has length greater than $Z$. By \eqref{eq:samples} some vertex $v$ receives more than $3H$. A cheap exchange through $s,v$ would have more than $3H$ of bad branches in the first tree, violating \eqref{eq:cheap}. Delete every non-$M$ edge incident with $v$. At least one is deleted since $v$ is on the cycle of $D$.

\begin{proof}[Proof of \cref{thm:local}]
For each anchor begin with a fresh copy of the graph.
\begin{enumerate}
\item Maximize $g-(\delta/3)c$. If its maximum is zero, end this branch. Otherwise run the replacements of Section~2, always returning any short profitable exchange found.
\item On stabilization construct the trees and run the three tests. Restart at step 1 whenever an edge is deleted.
\item If all tests pass, use the chain, sample selection and charging above to delete edges, and restart at step 1.
\end{enumerate}
All deletions preserve $M$ and all cheap exchanges through this anchor. With a witness of \eqref{eq:promise}, a correct anchor branch therefore cannot end with zero maximum. If every branch ends without an output, no witness exists.

For a fixed anchor each restart after deletion strictly decreases the number of available non-$M$ edges, so there are at most $|E|$ such restarts. Between them, the strictly increasing potential in \eqref{eq:raise} allows $O(n^2)$ replacements, with $O(n^2)$ reward tests per round of optimization. The laminar trees have $O(n)$ branches. Node pairs, paths and sample assignments are processed in polynomial time, with $S>1$. The floor in \eqref{eq:bonus} can be evaluated by an integer cube root after cubing the scaling factor. All costs have polynomial bit length. Weighted matching, rational dual construction, and operations on the resulting trees have polynomial bit complexity. All choices can use fixed tie orders.
\end{proof}

\section{A target segment after local search stalls}\label{sec:stall}
We now use $T$ for an unknown target matching that may differ from $M$ on many cycles. The width $\Lambda$ below measures the guaranteed increase along a segment of a target cycle.

\subsection{The search at a node}
Find a minimum-red matching to test feasibility and keep it as an initial candidate if feasible. For each integer $\kappa$ from 1 to $\min(k,\lfloor n/2\rfloor)$ we seek a matching of weight in $[(1-\eps)\kappa,\kappa]$. We require success only if $\kappa$ is attainable. Returning the best candidate suffices, including when the optimum is zero.

With $F$ from \cref{thm:local}, set
\begin{equation}\label{eq:outer-scale}
 \delta=\eps/4,\quad q=\lceil\eps\kappa\rceil,\quad
 L=\left\lfloor\frac{\eps\kappa}{4F}\right\rfloor,\quad H=2L,\quad \Lambda=\eps L/2.
\end{equation}
If $\Lambda<4096$, then $\kappa=O(\eps^{-5})$. Enumerate all partial matchings consisting of $\kappa$ red edges and test whether the remaining vertices can be perfectly matched in blue. Henceforth assume $\Lambda\ge4096$.

A search node consists of fixed edges forming a partial matching and a partition of the remaining vertices into blocks. No edge between distinct blocks remains. Initially there are no fixed edges and only one block. Compute a minimum-red residual matching $M$. Discard the node if none exists or if the total weight including fixed edges exceeds $\kappa$. Accept if the total is greater than $\kappa-q$, since the weight is integral.

Otherwise run \cref{thm:local} on the entire residual graph. An improvement increases the total weight by at most $FH=2FL\le\eps\kappa/2\le q$, hence respects the bound. Apply the improvement, check acceptance, and repeat if needed. There are at most $n$ improvements. \emph{Discard the internal edge deletions of each local call.} A stall means that the local theorem certifies the absence of \eqref{eq:promise} in the original residual graph of this node.

\subsection{Making an unknown segment inexpensive}
Suppose the node stalls and a target of total weight $\kappa$ respects all decisions. Let $T$ be its residual part. For each cycle $C$ of $M\dif T$ use subscripts for the quantities of the exchange on $C$. Because the fixed edges cancel,
\[
 \sum_C g_C\ge q\ge\eps\kappa,\qquad \sum_C a_C\le\kappa .
\]
Some $C$ has $g_C\ge\eps a_C>0$. Necessarily $a_C>2L$ by the stall. This cycle lies in one block.

Orient $C$. Take $L$ consecutive red $T$-edges in their cyclic red order. Write $R$ for these red edges and $P$ for the interval of all $T$-edges from the first through the last, including intervening blue edges. Among the $a_C$ choices each $T$-edge occurs at most $L$ times. The sum of $\bar w_e$ on the cycle's $T$-edges is $l_C$. Some choice satisfies
\[
 \sum_{e\in P}\bar w_e\le Ll_C/a_C\le(1-\eps)L .
\]
On the entire residual graph define
\begin{equation}\label{eq:newcost}
 d_e=c_e-(2-\delta)\ind_{\{e\in R\}} .
\end{equation}
Then $|d_e|\le c_e$. Moreover $M$ is optimal. Otherwise an exchange $X$ of negative cost would satisfy
\[
 a(X)+l(X)<(2-\delta)|X\cap R|
     \le(2-\delta)\min\{L,a(X)\}.
\]
Thus $a(X)<2L$ and $g(X)>\delta a(X)>0$, contradicting the stall. On the other hand,
\begin{equation}\label{eq:segment}
 -d(P)=(1-\delta)L-\sum_{e\in P}\bar w_e
     \ge(\eps-\delta)L\ge \Lambda .
\end{equation}
The interval and the cost are only for the existence proof. The algorithm never enumerates $R$.

\subsection{Separated absolute coordinates}
Mark the initial vertex of each edge in $R$ with one unit. Denote the resulting measure by $\nu$, of total mass $L$. Root an optimal dual tree of \eqref{eq:newcost} at a centroid for $\nu$. Fix this root first, since the location of rises for a nonoptimal exchange can depend on the root.

Use \cref{sec:signed} on the exchange that flips only $C$. Let $S(j)$ be the corrected coordinate at the initial graph vertex of the $j$th cycle $T$-edge $e_j$ in traversal order. Since motion is nondecreasing outside the jumps and slack is nonnegative, $S(j+1)-S(j)\ge-d(e_j)$.

Start a prefix sum of $-d(e_j)$ at zero on $P$. For $0<u<\Lambda$, let $j(u)$ be the first step to cross $u$ upward, ignoring ties on a finite set of levels. Such a step exists by \eqref{eq:segment}. Only a red edge of $R$ can raise the sum, by at most one. For $u<v$ the prefix before the later step is at least $v-1$, while that before the earlier step is at most $u$. Hence
\begin{equation}\label{eq:first}
 S(j(v))-S(j(u))\ge v-u-1 .
\end{equation}
This also covers coincident steps. Levels whose signed values lie in an interval of width $r$ thus have total length at most $r+1$. If the tenth and ninetieth percentiles of $|S(j(u))|$ differed by less than $\Lambda/8$, two signed intervals would cover at least $0.8\Lambda$ levels by length, contradicting $2(\Lambda/8+1)<0.8\Lambda$. A single step accounts for length at most one. There is consequently some $a_*\ge0$ such that each of
\begin{equation}\label{eq:groups}
 |S(j)|\le a_*,\qquad |S(j)|\ge a_*+\Lambda/8
\end{equation}
holds on at least $\Lambda/10$ distinct marks.

\section{A separator for each fractional comparison point}\label{sec:sep}
Fix a point $x$ satisfying
\[
 x\in\operatorname{conv}\{\ind_X:X\text{ is a residual perfect matching}\},
 \qquad w(x)\le2\kappa .
\]
The weight bound applies to the average. An individual matching in a decomposition of $x$ can exceed it. For a cut $U$ put $t_x(U)=x(\partial U)$. Write
\[
 W=16\kappa,\qquad b_*=\Lambda/4096,\qquad Q_*=2^{14} W/\Lambda,\qquad
 J_*=\lceil2^{22} W/\Lambda\rceil .
\]
Here $Q_*$ bounds the excess at the truncation depth, and $J_*$ bounds the total load of the cut we seek.
\begin{lemma}[Separator]\label{lem:sep}
At the stalled node above, for every such $x$ there is a cut $U$ of the residual vertex set $V$ satisfying
\begin{equation}\label{eq:sep}
 \min\{\nu(U),\nu(V\setminus U)\}\ge b_*,
 \qquad t_M(U)+t_T(U)+t_x(U)\le J_* .
\end{equation}
The measure $\nu$ is fixed independently of $x$.
\end{lemma}

\subsection{A charge on subtrees}
Work in the tree of \eqref{eq:newcost}. For a point $F$ inside a branch let $A$ be its lower shore, $b_A$ the inner endpoint of the unique crossing $M$-edge and $U_X(A)$ the inner endpoints of all crossing edges of a matching $X$. In sums over descendants of $F$ include just the portion below $F$ of the branch containing it. We have
\begin{equation}\label{eq:subtree}
 q_F(b_A)-\sum_{v\in U_X(A)}q_F(v)=
 \sum_{e\in X[A]}(d_e-s_e)-
 \sum_{B\text{ below }F} z_B(t_X(B)-1).
\end{equation}
Indeed sum $q_F(v)$ over $A$ using $M$ and then $X$. For each internal pair the sum equals its cost minus slack plus twice the length shared by the paths from $F$ to its ends. The coefficient of a shared branch $B$ is $|B|-1$ for $M$ and $|B|-t_X(B)$ for $X$. This gives the identity, since internal $M$-edges have zero cost and slack.

Define
\[
 K_X(F)=\sum_{e\in X[A]}(|d_e|+s_e)+
     \sum_{B\text{ below }F}z_B(t_X(B)-1),\qquad
 V_X=\sum_{e\in X}|d_e|+d(X).
\]
For disjoint subtrees $\sum_F K_X(F)\le V_X$ by \eqref{eq:dual}. Fix any convex decomposition $x=\sum_i\lambda_i\ind_{X_i}$. In a sum over $M,T,x$, the last term means the weighted average over the $X_i$, with weights $\lambda_i$. We need no algorithm for finding the decomposition. Since $|d_e|\le c_e$, $c(M)=0$, $c(T)\le2\kappa$ and $c(x)\le w(x)+w(M)\le3\kappa$,
\begin{equation}\label{eq:sumcost}
 \sum_{X=M,T,x}V_X\le W,\qquad
 \sum_{X=M,T,x}\sum_A z_A(t_X(A)-1)\le W .
\end{equation}

\subsection{Truncation}
Attach graph vertices as separate leaves of length zero. Cut the tree at depth $h\in(\Lambda/2^{14},\Lambda/2^{13})$. Each resulting lower subtree is a cell, as is each individual shallower leaf. Integrate the excess crossings over depth in this interval. By \eqref{eq:sumcost} there is a depth avoiding all nodes with
\begin{equation}\label{eq:cells}
 \sum_{A\text{ cell}}\sum_{X=M,T,x}(t_X(A)-1)\le Q_* .
\end{equation}
This is one common depth for $M,T$ and all terms of $x$. A singleton contributes zero. Each cell has mass at most $L/2$ by the centroid choice.

If at most $\lfloor J_*/4\rfloor$ cells together hold at least $b_*$ marks, take cells from this collection until reaching $b_*$. The union has mass at most $b_*+L/2$ so its complement has mass at least $b_*$. Every edge crossing the union crosses a selected cell. Summing their loads gives at most $3\lfloor J_*/4\rfloor+Q_*\le J_*$, since each cell contributes a baseline of three and the total excess is bounded by \eqref{eq:cells}. Henceforth assume every such collection holds fewer than $b_*$ marks.

\subsection{Transferring the two groups of marks}
On the truncated tree put $\beta=0$ at the root and, moving from a point $F$ to a deeper point $F'$ on one branch with lower shore $A$, prescribe
\[
 \beta_{F'}-\beta_F=|q_F(b_A)|-|q_{F'}(b_A)|.
\]
This new function has $|\beta_F|\le h$. Assign to every vertex of a cell $A$ with attachment point $F_A$ the value
\[
 f(A)=\beta_{F_A}+|q_{F_A}(b_A)|.
\]
For a singleton use the vertex itself as the base and set its subtree charge to zero.

Call a cell exceptional if $t_T(A)>1$, if $K_T(F_A)>\Lambda/1024$, or if it contains either endpoint of the alternating path from the start of the first edge of $P$ to the end of the last. There are at most $Q_*+1024W/\Lambda+2\le\lfloor J_*/4\rfloor$ such cells. Together they contain fewer than $b_*$ marks.

For a mark of \eqref{eq:groups} in any other cell,
\begin{equation}\label{eq:labeltransfer}
 \big|f(A)-|S(j)|\big|\le2h+\Lambda/1024<\Lambda/256 .
\end{equation}
For a shallow singleton both corrections have magnitude at most $h$. Otherwise the path has both ends outside the cell, so a visit containing the mark must use the unique $M$ and $T$ crossings. Both are on $C$. At the passage of the crossing $M$-edge through $F_A$, the absolute corrected coordinate differs from $f(A)$ by at most $2h$, accounting for $\Phi$ and $\beta$.

From this passage to the mark follow the visit, in reverse if necessary. Jumps use only internal $T$-edges and cost at most $\sum_{e\in T[A]}(|d_e|+s_e)$ in absolute value. On every descendant branch $B$ the motion costs at most $z_B(t_T(B)-1)$ by Lemma~\ref{lem:var}. Indeed flipping just $C$ gives at most $t_T(B)$ crossings. Each other cycle removes at most one $M$ crossing and, if it removes one, must add at least one by parity. The total variation on the portion followed is therefore bounded by $K_T(F_A)$. A mark at the start of an exiting $T$-edge is covered because we stop at that vertex before traversing the edge. This proves \eqref{eq:labeltransfer}.

For every threshold in
\[
 I=(a_*+\Lambda/32,\ a_*+\Lambda/16)
\]
the cells above it and the remaining cells each contain at least $\Lambda/10-b_*\ge b_*$ marks by \eqref{eq:groups}.

\subsection{Bounding the crossing count}\label{sec:coarea}
Work first with an integral matching $X$ from $M,T,X_1,X_2,\ldots$. Charge in full every boundary edge of a cell with $t_X(A)>1$. After summing for $M,T$ and averaging for $x$, the cost of all such edges is at most $2Q_*$ at each threshold, by \eqref{eq:cells} and $t_X(A)\le2(t_X(A)-1)$ on these cells.

Edges internal to one cell never cross a threshold. For each remaining intercell edge $uv$, the measure of thresholds that separate it equals the absolute difference of its two cell values clipped to $\overline I$. Bound the difference by following the path between cells.
\begin{enumerate}
\item At the lowest common ancestor $F$, compare $\beta_F+|q_F(u)|$ and $\beta_F+|q_F(v)|$. Their difference is bounded by $|q_F(u)+q_F(v)|\le |d_{uv}|+s_{uv}$. Summed over the three matchings this costs at most $W$.
\item Along each arm toward an endpoint $v$, follow the clipped value of $\beta_F+|q_F(v)|$ down to the cell. The clipped value is $2$-Lipschitz. On a segment where the base and endpoint coordinates have the same fixed sign, the two changes cancel exactly.
\item At the cell replace the endpoint by the base. There is only one crossing for this matching at the cell. By \eqref{eq:subtree} the cost is at most $K_X(F_A)$, summing to at most $W$.
\end{enumerate}
In step 2 a branch $B$ with $t_X(B)>1$ is followed by at most $t_X(B)$ arms. Its contribution summed over branches and matchings is at most $4\sum_X\sum_B z_B(t_X(B)-1)\le4W$.

Consider now a truncated branch $B$ with $t_X(B)=1$ and crossing endpoint $v$ in $B$. Along this branch $K_X(F)$ is constant, since its only length-dependent term has coefficient $t_X(B)-1=0$. We claim that any variation of the clipped value requires $K_X(F)\ge \Lambda/256$.

Indeed, by \eqref{eq:subtree}, $|q_F(v)-q_F(b_B)|\le K_X(F)$. If the clipped value varies, at some point $F_0$ we have $|q_{F_0}(v)|\ge \Lambda/32-h$, since $|\beta_{F_0}|\le h$ and $a_*\ge0$. The branch has length at most $h$. Thus $|q_F(v)|\ge \Lambda/32-2h>\Lambda/256$ everywhere on it. If $K_X(F)<\Lambda/256$, both coordinates have the same fixed sign on the whole branch. They decrease at the same rate, so $\beta_F+|q_F(v)|$ is constant by the definition of $\beta$, a contradiction.

For this $X$, retain the deepest such varying branches, meaning those with no varying single-crossing descendant. Their lower subtrees are disjoint, so there are at most $256V_X/\Lambda$ of them. Every contributing branch lies on a path from the lower end of a retained branch to the root. These paths may overlap, but their union has length at most $h\cdot256V_X/\Lambda$. Only one arm uses any contributing point because $t_X(B)=1$. With the Lipschitz factor two, summing for $M,T$ and averaging for $x$ gives a contribution at most $2h\cdot256W/\Lambda\le W$.

For edges outside the full charge, the four bounds sum to $W+W+4W+W=7W$. The interval $I$ is common to all terms. We average their crossing loads at each threshold \emph{before} choosing the threshold. Since $|I|=\Lambda/32$, some single threshold gives a total load at most $2Q_*+224W/\Lambda\le J_*$. Both balance bounds hold throughout $I$, proving Lemma~\ref{lem:sep}.\hfill$\square$

\clearpage
\section{Listing cuts without the target}\label{sec:listing}
\subsection{Encoding the unknown marks}
Let $\xi=b_* /(10J_*)$. Traverse $C$ from a fixed starting vertex, accumulating the measure $\nu$. Whenever a positive multiple of $\xi$ is reached or passed, record the mark's vertex, allowing repetitions. This multiset $\cA$ has size at most $L/\xi$.

In a single interval of the resulting linear order, the mass differs from $\xi$ times the record count by at most $\xi$, by subtracting the two prefix floors. The vertices on one side of a cut $U$ form at most $1+t_M(U)+t_T(U)$ intervals. Therefore
\begin{equation}\label{eq:anchor}
 \Big|\nu(U)-\xi\,|\cA\cap U|\Big|\le
       \xi(1+t_M(U)+t_T(U)).
\end{equation}
Call a cut allowed if both sides have at least $b_* /(2\xi)$ records. For the correct $\cA$ all cuts in \eqref{eq:sep} are allowed. Conversely an allowed cut with $t_M+t_T\le2J_*$ has at least $b_*/2-\xi(1+2J_*)\ge b_*/5$ marks on each side.

\subsection{The comparison point need not be known}
For each block, enumerate all multisets of its vertices of size at most $\lfloor L/\xi\rfloor$. For each guess start with $x=\ind_M$ on the entire residual graph. Let $m$ denote its edge count. Discard a stalled node with $m=0$. For $m\ge1$ perform at most $2m^2+1$ iterations of the following rule.
\begin{enumerate}
\item If $w(x)>2\kappa$, take $v=-w/\kappa$.
\item Otherwise minimize the capacity $\ind_M+x$ over allowed cuts. Enumerate the two-side assignments of records, discard inconsistent guesses at repeated vertices, and contract each of the two prescribed sets to a terminal for an ordinary minimum cut. If no assignment works or the minimum exceeds $J_*$, end this guess. Otherwise append the minimizing cut $U$ to the list and put $v=\ind_{\partial U}$.
\item Set $y=x+v/m$ and initialize $z=x$ once. In the inner loop find an incidence vector $Z$ of a matching minimizing $\langle z-y,Z\rangle$. If
\[
 \langle z-y,z-Z\rangle\le1/(4m),
\]
finish this outer iteration by setting $x=z$. Otherwise replace $z$ by $z+(Z-z)/(4m^2)$ and repeat the inner minimization with the new $z$ and the same $y$.
\end{enumerate}

\begin{lemma}[Listing guarantee]\label{lem:list}
For the block containing $C$, the list contains a cut with $t_M+t_T\le2J_*$ and at least $b_*/5$ marks on each side. Listing all cuts takes time $N^{O(1+LJ_*/b_*)}$.
\end{lemma}
\begin{proof}
Both $x$ and $z$ stay in the matching polytope by convexity. Thus $z,Z\in[0,1]^m$ and $\|z-Z\|^2\le m$. Since $\|v\|^2\le m$ for either direction, initially $\|z-y\|^2\le1/m$. A nonterminal inner update with $\alpha=1/(4m^2)$ decreases this squared distance by
\[
 2\alpha\langle z-y,z-Z\rangle-\alpha^2\|z-Z\|^2
 > 2\alpha/(4m)-\alpha^2m=1/(16m^3).
\]
Thus $16m^2+1$ inner tests suffice.

For the correct guess there is no early termination in step 2 by Lemma~\ref{lem:sep}. Until a cut of the claimed crossing load is listed, in either update
\[
 \langle v,\ind_T-x\rangle\ge1.
\]
Indeed $w(x)>2\kappa$ and $w(T)\le\kappa$ imply it in step 1. In step 2 subtract $t_M+t_x\le J_*$ from $t_M+t_T>2J_*$. Thus
$\|y-\ind_T\|^2\le\|x-\ind_T\|^2-1/m$.
At inner termination the optimality of $Z$ gives
$\langle z-y,z-\ind_T\rangle\le1/(4m)$.
Expanding $\|y-\ind_T\|^2$ about $z$ shows that the update reduces squared distance to $\ind_T$ by at least $1/(2m)$. The initial squared distance is at most $m$. Hence the list must contain a good cut within the prescribed number of iterations. Use \eqref{eq:anchor} for its balance. There is no need to recognize it.

\smallskip
\noindent\emph{Bit complexity.} Let $r$ count all inner updates since the start of this multiset guess, across all outer iterations. Set $B_r=(4m^2)^r$. Initially $x$ is integral. An inner update replaces $z$ by $((4m^2-1)z+Z)/(4m^2)$ with $Z$ integral. Since $B_r$ divides $B_{r+1}$, both $B_r x$ and $B_r z$ are integral after $r$ updates, including when $x$ was saved earlier. No denominator of a temporary $y$ enters this recurrence.

We can scale cut capacities by $B_r$ and matching costs by $m\kappa B_r$, since $\kappa v$ is integral. In particular
\[
 C_r=m\kappa B_r(z-y)=m\kappa(B_rz-B_rx)-B_r(\kappa v)
\]
has integral coordinates of magnitude at most $2m\kappa B_r$. The stopping test becomes the integer comparison
\[
  4\langle C_r,B_r(z-Z)\rangle\le\kappa B_r^2 .
\]
Only the optimizing cut or matching is needed from each oracle. With $r\le(2m^2+1)(16m^2+1)$, the common denominator has $O(m^4\log(m+1))$ bits. The scaled inputs and the sums in the test use $O(m^4\log(m+1)+\log(\kappa+1))$ bits. Each oracle call therefore takes polynomial time. Writing $a=\lfloor L/\xi\rfloor$, there are at most $(n+1)^a$ multiset guesses per block and $2^a$ assignments per iteration. Since $a\le 10LJ_*/b_*$, this gives the claimed bound.
\end{proof}

\section{Progress under splitting and total time}\label{sec:finish}
For each listed cut restrict it to the block used to guess its records. Enumerate every partial matching of at most $2J_*$ edges across this restricted cut, allowing the empty set and either color. Fix its edges, remove their endpoints, and split the block along the cut, deleting remaining edges across it. Leave other blocks alone. In each child restart the minimum-weight step of \cref{sec:stall} over the whole residual graph.

\begin{proof}[Proof of \cref{thm:main}]
Fix one original target $T_0$ of weight $\kappa$. Give each vertex $v$ weight $m_v=1$ if its $T_0$-edge is red and zero otherwise. The total is $2\kappa$. In any node preserving $T_0$, its restriction is the target $T$ used in the preceding proof. If this node stalls, Lemma~\ref{lem:list} gives a cut for which we can choose exactly the crossing edges of $T$ in the designated block. This branch preserves $T_0$. All the marks lie in this block on distinct vertices of weight one. Immediately before removing endpoints, both sides therefore have weight at least $b_*/5$.

Let $\tau_*=b_*/8$ and consider
\[
 \Psi=\sum_{\text{remaining blocks }P}
       \left(\sum_{v\in P}m_v-\tau_*\right)_+,\qquad (a)_+=\max(a,0).
\]
If the two sides have masses $x,y\ge\tau_*$ before removal, endpoint deletion can only decrease them. Thus the drop in $\Psi$ is at least
\[
 x+y-\tau_*-(x-\tau_*)_+-(y-\tau_*)_+=\tau_*.
\]
Marks can disappear on fixed edges. The weights for the analysis never change when the algorithm changes $M$.

Cap the number of splits at $\lceil2\kappa/\tau_*\rceil+1$, discarding a stalled branch at this depth. Starting from $\Psi\le2\kappa$, the preserving choices must reach acceptance before the cap. For an unattainable guess every returned candidate is still a feasible matching. Taking the best over guesses, including the initial feasible solution, proves the ratio.

In the large case $\Lambda\ge4096$, \eqref{eq:outer-scale} gives $\Lambda=\Theta(\eps^5\kappa)$ even with rounding. Consequently
\[
 J_*=O(\eps^{-5}),\qquad \kappa/b_*=O(\eps^{-5}),\qquad L/b_*=O(\eps^{-1}).
\]
Each local search is polynomial. Listing cuts and guessing crossing edges take $N^{O(1+LJ_*/b_*+J_*)}=N^{O(\eps^{-6})}$ time per node and bound its number of children by the same quantity. Depth is $O(\eps^{-5})$. Including the small case and the target loop, the bit complexity is $N^{O(\eps^{-11})}$.
\end{proof}

\paragraph{Size of the constants.}
The guarantee is asymptotic. Both $F=(64K/\eps)^3$ and the threshold for exhaustive enumeration are large. We make no claim of practical efficiency.

\section*{Formal verification}
\paragraph{The verified guarantee.}
We formalized \cref{thm:main} in Lean~4.38.0-rc2. The theorem
\texttt{EMBits.Concrete.verified} establishes correctness and a running time bound for the solver \texttt{EMFinal.run}. For $\eps=p/d$, the solver reports infeasibility exactly when no feasible matching exists. Otherwise it returns a feasible $X$ with $(d-p)w(Y)\le d\,w(X)$ for every feasible $Y$. It retains the original indices of parallel edges.

The implementation sets $r=\lceil d/p\rceil$ and uses $1/r\le\eps$ as its internal tolerance. It includes $\kappa=0$ in the target loop and accepts a matching of weight at most $\kappa$ whenever $r(\kappa-w(X))\le\kappa$. This also covers the case of zero optimum.

\paragraph{Bit complexity.}
The input consists of $n$ in unary, a list of edges with binary endpoint labels and a color bit, and $p,d,k$ in binary. For input length $N$, the theorem
\texttt{EMBits.Concrete.deterministic\_ptas} gives a single deterministic multitape Turing machine with a binary alphabet. Its running time and work space are each at most
\[
 C_0(N+1)^{C_1 r^{11}}
\]
for absolute constants $C_0,C_1$. Since $r\le 2/\eps$, this yields the bound in \cref{thm:main}.

\paragraph{From local search to the full computation.}
The formalization uses Mathlib, the multitape model of CSlib and the weighted blossom algorithm from \texttt{cslib-frontier}~\cite{cslib}. The machine computes a minimum-weight matching, recovers and checks a laminar dual, and uses the two trees to select an edge for deletion. The time bound also covers the projection updates and the capacity-scaling algorithm for two-terminal cuts.

A depth-first traversal stores pending subproblems and partially enumerated tables on a stack. The proof bounds both the number of transitions and the growth of the encoded stack and candidate list. It also shows that the traversal preserves candidate order, so the machine returns the same edge indices as the recursive solver even when several matchings tie.

\paragraph{Reproducibility.}
The verification supplement (v7) contains the Lean sources, dependency revisions and replay scripts. Both theorems depend only on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{Use of AI.}
The author proposed extending the bipartite separator approach and directed the investigation of blossom cuts. OpenAI ChatGPT and Codex contributed substantially to the mathematical arguments, counterexample searches, writing, reference checks and verification files. Comments generated by Google Gemini informed revisions to the exposition and bit-length analysis.


\clearpage
\begin{thebibliography}{10}
\small
\bibitem{cong} Y. Cong.
A deterministic quasipolynomial algorithm for bipartite Exact Matching.
\hexref{2612.10078v1}.
\bibitem{cslib} B. Bailey and the cslib-frontier contributors.
Weighted perfect-matching duality and the weighted blossom algorithm.
\emph{cslib-frontier}, Lean source, revision
\href{https://github.com/cslib-community/cslib-frontier/tree/5b6b1de371089b96f806bb94b541bc5ffed8ae61/CslibFrontier/Algorithms/Lean/Matching}{\texttt{5b6b1de37108}}, 2026.
\bibitem{demw} A. D\"urr, N. El Maalouly and L. Wulf.
An approximation algorithm for the exact matching problem in bipartite graphs.
\emph{APPROX/RANDOM 2023}, LIPIcs 275, 18:1--18:21, 2023.
\doi{10.4230/LIPIcs.APPROX/RANDOM.2023.18}.
\bibitem{edmonds} J. Edmonds.
Maximum matching and a polyhedron with 0,1-vertices.
\emph{J. Res. Natl. Bur. Standards Sect. B} 69B, 125--130, 1965.
\doi{10.6028/jres.069B.013}.
\bibitem{goel} D. Goel.
Deterministic Exact Matching in subexponential time.
\href{https://arxiv.org/abs/2612.04427}{arXiv:2612.04427}, 2026.
\bibitem{mvv} K. Mulmuley, U. V. Vazirani and V. V. Vazirani.
Matching is as easy as matrix inversion.
\emph{Combinatorica} 7, 105--113, 1987.
\doi{10.1007/BF02579206}.
\bibitem{py} C. H. Papadimitriou and M. Yannakakis.
The complexity of restricted spanning tree problems.
\emph{J. ACM} 29(2), 285--309, 1982. \doi{10.1145/322307.322309}.
\bibitem{bip} Y. Ryuzaki.
A deterministic PTAS for bipartite Exact Matching optimization.
\hexref{2612.04343v2}.
\bibitem{vondrak} J. Vondr\'ak.
\href{https://theory.stanford.edu/~jvondrak/CS369P/lec6.pdf}{Weighted non-bipartite matching}.
CS 369P, Lecture 6, Stanford University, 7 October 2010, Sections 1.2--1.4.
Notes by I. Post.
\bibitem{yuster} R. Yuster.
Almost exact matchings.
\emph{Algorithmica} 63, 39--50, 2012.
\doi{10.1007/s00453-011-9519-0}.
\end{thebibliography}
\end{document}